\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm,top=26mm,bottom=25mm,headheight=15pt,headsep=6mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[sc]{mathpazo}
\usepackage{amsmath,amssymb,amsthm,fancyhdr,xcolor,booktabs,array,tikz}
\usetikzlibrary{arrows.meta}
\usepackage[unicode=true,colorlinks=true,bookmarksopen=true]{hyperref}
\definecolor{coal}{HTML}{242424}
\definecolor{slate}{HTML}{494949}
\hypersetup{pdftitle={Reversing the links of an interference network},
pdfauthor={Mack Grenfell},
pdfsubject={Information theory. Arguments developed by OpenAI Codex agents, checked and written up by Claude Opus 5.6, under Mack Grenfell's direction. No human mathematical review or peer review.},
linkcolor=coal,citecolor=coal,urlcolor=coal}
\fancypagestyle{first}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\makeatletter
\renewcommand\section{\@startsection{section}{1}{\z@}{-3ex plus -1ex minus -.2ex}{1.3ex plus .2ex}{\normalfont\Large\bfseries\color{coal}}}
\makeatother
\newtheoremstyle{article}{8pt}{8pt}{\itshape}{}{\color{coal}\bfseries}{.}{.5em}{}
\theoremstyle{article}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\topic}[1]{\par\medskip\noindent{\color{coal}\bfseries #1.}\enspace}
\newcommand{\D}{\mathcal D}
\newcommand{\M}{\mathcal M}
\newcommand{\T}{\mathcal T}
\newcommand{\Ent}{\mathcal E}
\newcommand{\RR}{\mathbb R}
\newcommand{\CC}{\mathbb C}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\FF}{\mathbb F}

\newcommand{\eps}{\varepsilon}
\newcommand{\rev}{G^{\mathrm{rev}}}
\newcommand{\du}{^{\perp}}
\newcommand{\nn}{\smallsetminus}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\begin{document}
\thispagestyle{first}
\begingroup\setlength{\parindent}{0pt}
{\fontsize{23}{27}\selectfont\bfseries Reversing the links\\
of an interference network\par}
\vspace{9pt}
{\color{slate}Mack Grenfell\hfill v1.0.0 \enspace 2 January 2027\par}
\vspace{14pt}
\small\textbf{Abstract.}
In a wireless network where every present link has gain one, turn every
interfering link around. Linear schemes achieve the same rates in both
directions. We show that unrestricted codes need not. There is an
explicit acyclic single-antenna network whose best total of degrees of
freedom strictly drops on reversal. In the reversed network, silencing all
but a set of users that do not interfere is optimal among all codes. In
the original network no linear scheme is optimal. The example comes from a network built from a balanced entropy inequality.
In one direction its best weighted sum is given exactly by how far the polymatroid dual of the
inequality fails. In the other it is bounded by how far the inequality itself fails. The same construction shows that for every $r\ge2$
the closed entropy region of $r$ variables, cut off at one bit per
variable, is a face of the region of some unit-gain
network. Assuming a recent preprint on information inequalities, no
algorithm decides whether coding can beat the best interference-free
schedule.\par\smallskip
\textbf{Provenance.} OpenAI Codex agents developed the arguments. Claude Opus 5.6 checked them, repaired gaps
and wrote the paper, under Mack Grenfell's direction. No person has checked
the mathematics, and it has not been peer reviewed.\par
\endgroup

\section{Results}\label{intro}
A finite loopless directed graph $G$ describes transmitter and receiver
pairs, one for each vertex in its set $\mathcal U$ of users. An arc $i\to j$ means that receiver $j$ hears transmitter $i$. At
each use of the channel
\begin{equation}\label{channel}
 Y_j=X_j+\sum_{i\to j}X_i+Z_j ,
\end{equation}
with scalar real or complex inputs of power $P$ and independent Gaussian
noise. Every gain present is exactly one, and everybody knows this. Each
transmitter has its own message, and there is no feedback or cooperation.
Write $\D(G)$ for the closed region of degrees of freedom, where one unit
is the rate of an isolated user as $P\to\infty$, and $\Sigma(G)$ for the
largest sum $\sum_jd_j$ over $d\in\D(G)$. Let $\rev$ have all arcs
reversed. Call a set of users \emph{interference-free} if no arc joins two
of them in either direction, and let $\alpha(G)$ be the size of the largest
such set. Activating one shows $\Sigma(G)\ge\alpha(G)$, and
$\alpha(G)=\alpha(\rev)$.

\begin{theorem}[Reversal]\label{main}
There is an explicit acyclic graph $H$ with
\[
 \Sigma(H)>\Sigma(H^{\mathrm{rev}})=\alpha(H).
\]
The difference exceeds $1/200$. Every linear scheme on $H$ has total at most
$\alpha(H)$.
\end{theorem}

\noindent Thus on $H$ coding beats every interference-free schedule and
every linear scheme. On $H^{\mathrm{rev}}$ nothing does. The statement holds
for real channels, for complex channels, and for noiseless addition over
every finite field. The codes are arbitrary.

The example is large. With positive integer weights on the
users, the separation already occurs on a graph with 31 users, listed in
Section~\ref{example}. Removing the weights by our general recipe gives
$3{,}142{,}766$ users, with $\alpha(H)=1{,}570{,}536$. We have
not tried to make $H$ small.

\topic{What is already known}
\textbf{For index coding, the effect of reversal was found first by Yinfei
Yan.} The manuscript of 25 December 2026 \cite{Yan} gives a nine-vertex graph on which reversing every arc
changes the optimal broadcast rate. On the reversed graph a linear code is optimal among all codes, while on the
original no linear code is, the same pattern as in Theorem~\ref{main}. The manuscript also answers the question of Baber et
al.\ \cite[Problem 6.8]{Baber} on guessing numbers. We claim no priority on
index coding or guessing numbers. This paper is about wireless interference.

The two settings are linked in one direction only. The degrees of
freedom region lies inside the capacity region of the matching index coding
problem \cite[Theorem 4.1]{Jafar}. An index code, however, has one encoder that
sees all messages, while here each transmitter sees only its own.
Yan's forward code covers the message space by translates of one set and uses such an encoder, and the manuscript makes no claim about interference
channels. We do not know whether that nine-vertex graph also separates the
wireless rates. If it does, it is a far smaller example than ours.

For linear schemes, rates are preserved by reversal \cite[Theorem
4.15]{Jafar}. Related statements hold for linear deterministic networks
\cite{RPV} and for linear alignment with several antennas \cite{GCJ}. Jafar calls
an information theoretic version of this duality ``an interesting open
problem'' \cite[\S4.9]{Jafar}, and says in \S5 that it is not clear whether linear
solutions suffice. In that model the transmitters know which links exist
but not their gains. Theorem~\ref{main} answers both questions in the negative
when all gains are one and known. It does not settle that model,
because our forward code is only proved for unit gains. For wired networks, non-reversibility of multiple unicast problems is due to
Dougherty and Zeger \cite{DZ} and Riis \cite{Riis}.

\topic{The source of the asymmetry}
Let $N=\{1,\dots,n\}$. For a set function $h$ on $N$ with
$h(\varnothing)=0$, its polymatroid dual is
\begin{equation}\label{dual}
 h\du(S)=\sum_{i\in S}h(i)+h(N\nn S)-h(N).
\end{equation}
Kaced \cite{Kaced} proved that duality does not preserve information inequalities,
even for balanced ones, with five variables. Wu, Liu and Kang \cite{WLK} report that four
variables are enough. Our network reads an inequality in one direction
and its dual in the other.

Let $\Ent_n$ be the closure of the set of entropy vectors $(H(W_S))_{S\subseteq N}$,
in bits, of $n$-tuples of finite random variables. A linear
form $\Phi(h)=\sum_{S\ne\varnothing}a_Sh(S)$ is \emph{balanced} if $\sum_{S\ni i}a_S=0$ for every
$i$. Put $\Phi\du(h)=\Phi(h\du)$ and
\begin{equation}\label{L}
 L(\Phi)=\max\Bigl\{-\Phi(h):h\in\Ent_n,\ \sum_{i\in N} h(i)\le1\Bigr\}.
\end{equation}
So $L(\Phi)\ge0$, with equality exactly when $\Phi\ge0$ is a valid
information inequality.

\begin{theorem}[Exact transfer]\label{transfer}
From a balanced form $\Phi$ on $n\ge2$ variables with integer coefficients
one can compute an acyclic graph $G$, positive integer weights $w$ and an
integer $K$ with
\[
 \max_{d\in\D(G)}w\cdot d=K+L(\Phi\du),\qquad
 K\le\max_{d\in\D(\rev)}w\cdot d\le K+L(\Phi).
\]
Here $K$ is the largest weight of an interference-free set of $G$.
\end{theorem}

\noindent If $\Phi$ is valid and its dual is not, the weighted sum
drops to the scheduling value $K$ on reversal.

\begin{theorem}[The entropy region as a face]\label{face}
For every $r\ge2$ one can compute an acyclic graph $H_r$ such that the set of
points of $\D(H_r)$ with the largest sum is affinely isomorphic to
\[
 \mathcal B_r=\{h\in\Ent_r:h(i)\le1\text{ for }i=1,\dots,r\}.
\]
The largest sum, the isomorphism and its inverse are rational and explicit.
\end{theorem}

\noindent The region is convex (Section~\ref{model}), so this set is an exposed face of it. Every vector of $\Ent_r$ is a multiple of one in $\mathcal B_r$, so the face determines all
linear information inequalities on $r$ variables. For $r\ge4$ the cone $\Ent_r$ is
not polyhedral \cite{Matus}, so neither is $\D(H_r)$.

\begin{corollary}[conditional on an unreviewed preprint]\label{avoid}
Assume \cite[Theorem 2]{Chen}. Then no algorithm decides, given a finite
acyclic graph $H$, whether $\Sigma(H)>\alpha(H)$.
\end{corollary}

\noindent Theorems~\ref{main}--\ref{face} use no recent preprint. The inequality and the
probability law behind Theorem~\ref{main} come from published work \cite{MMRV,Kaced}, and we verify both in full. Corollary~\ref{avoid}
concerns an exact comparison. It says nothing about
computing $\Sigma(H)$ to a given accuracy.

\topic{Relation to work on entropy and coding}
Chan and Grant \cite{CG08,CG} express network coding regions through entropy functions and show that
describing such regions is in general as hard as describing entropy functions. In index coding, exact encodings of entropy
optimisation are known. Nunley
\cite[Theorem 1]{Nunley} maps the maximum over $h$ with $h(N)=1$ of a minimum of rational
entropy forms to the broadcast rate of one graph, by an affine formula. An
earlier unsigned manuscript \cite[\S6.7]{Anadim} does this for integer forms under the
bounds $h(i)\le1$ used in Theorem~\ref{face}. Mergen
\cite{Mergen} announced that approximating broadcast rates is
computationally equivalent to approximating the entropy region. A
second construction maps a polymatroid to a graph whose excess rate lies
between two multiples of the distance to that region.
The pages have since been taken down, and we have read only the abstract.

Whole optimal faces have been prescribed before. Ganz \cite[Theorem A]{Ganz} realises every nonempty effectively closed convex
subset of a cube as the entire maximising face of a vector-linear index coding region, over every field of characteristic other than two. Lund and Xu
\cite[Theorem 1.1]{LX} realise the entropy region itself as an exposed face of cones of graph homomorphism counts. In
Theorem~\ref{face} the codes are unrestricted, the encoders are separate, and the face is a section of the entropy region
inside the rate region of an interference channel. The other new point is that one network is analysed in both directions. Sun and Jafar
\cite{SJ} showed that non-Shannon inequalities matter for index coding, and Lubetzky and Stav \cite{LS} that
nonlinear index codes can beat linear ones.

\section{Codes and two coding lemmas}\label{model}
Logarithms are binary. A code of block length $T$ has independent uniform
messages $M_j\in\M_j$, deterministic encoders $M_j\mapsto X_j\in\RR^T$ (or $\CC^T$) with average power at
most $P$ over messages and time, and one decoder per user. Noise has unit
variance, and is circular in the complex case. Write $\mathbf e$ for the sum over
users of the average error probabilities. Put $s=\frac12\log P$ over $\RR$
and $s=\log P$ over $\CC$. In the \emph{finite-field model} the inputs lie in $\FF_q$,
the sum in \eqref{channel} has no noise, and $s=\log q$.

The region $\D(G)$ is the set of $d\in\RR_{\ge0}^{\,\mathcal U}$ for which some sequence of codes has
$\mathbf e\to0$, $Ts\to\infty$, also $P\to\infty$ in the Gaussian
case, and $\liminf\log|\M_j|/(Ts)\ge d_j$ for all $j$. It is closed by a diagonal
choice, and bounded because a user alone has at most one unit. We write
$\D_\RR,\D_\CC,\D_q$ when the model matters. If $q=p^e$, writing $\FF_q$ as $\FF_p^e$ shows
$\D_q(G)=\D_p(G)$. Private
randomness would not help. Some value of the random seeds has error and power at most $2|\mathcal U|+2$ times
their means, and a constant factor in power does not change $s$ to first order.

We may always take the limits to be exactly $d_j$. Replace each $\M_j$ by an independent uniformly random subset of size
$\min(|\M_j|,\lceil2^{Tsd_j}\rceil)$. The expected error sum and the expected average power of each user do not increase. As above, some choice
of subsets has all of these at most $2|\mathcal U|+2$ times the original bounds, and the rates then tend to $d_j$.

\begin{lemma}[Restriction]\label{restrict}
If $d\in\D(G)$ and $G[S]$ is the subgraph induced on a set $S$ of users, then
$(d_j)_{j\in S}\in\D(G[S])$.
\end{lemma}
\begin{proof}
Fix the messages of the users outside $S$ to values for which the
errors of the users in $S$ sum to at most $\mathbf e$. The
signals of these users are then known constants. Each receiver in $S$ adds the ones that it would have heard in $G$, and uses its old decoder.
\end{proof}

\begin{lemma}[Treating interference as noise]\label{noise}
Let $X_j\in\FF_p^N$ be independent random vectors and
$Y_j=X_j+\sum_{i\to j}X_i$. Then
$\bigl(I(X_j;Y_j)/(N\log p)\bigr)_j\in\D_p(G)$.
\end{lemma}
\begin{proof}
Use blocks of $N$ channel uses as single letters. Draw the codewords of each user
independently, with letters distributed as $X_j$, at rate $I(X_j;Y_j)-\eps$ if this is
positive, and one random codeword otherwise. Over the random
choice of all codebooks, the transmitted word of user $j$ and its received word are
independent copies of $(X_j,Y_j)$, and every other codeword of user $j$ is
independent of that received word. Joint typicality decoding therefore has
expected error tending to zero at each receiver. Some single choice of
codebooks has small error sum. Let the length grow and then $\eps\to0$.
\end{proof}

\begin{lemma}[From prime fields to Gaussian channels]\label{lift}
If $d\in\D_p(G)$ for infinitely many primes $p$, then $d\in\D_\RR(G)$ and
$d\in\D_\CC(G)$. The codes obtained exist at every sufficiently large power.
\end{lemma}
\noindent The first part of the proof turns integer inputs into rates given by Shannon entropies. This follows a known line. Wu, Shamai and Verd\'u \cite{WSV}
expressed degrees of freedom through information dimension, and Stotz and B\"olcskei
\cite[Theorem 3]{SB} through Shannon entropies. We give a direct proof for unit gains.

\begin{proof}
\emph{Integer inputs.} Let $X_j\in\ZZ^N$ be independent with finitely many values,
$Y_j=X_j+\sum_{i\to j}X_i$, and $D>0$ with $H(Y_j)\le D$ for all $j$. We show
first that $(I(X_j;Y_j)/D)_j\in\D_\RR(G)$.
The map $x\mapsto\sum_kx_kR^k$ is linear, and for large $R$ it is injective on the
finitely many values of the inputs, of the interfering sums and of the outputs. So we may take $N=1$
without changing any of these entropies.

Fix $\delta>0$ and take $r$ independent copies
$X_j^{(1)},\dots,X_j^{(r)}$. In one real channel use let transmitter $j$ send
$A\sum_\ell t_\ell X_j^{(\ell)}$, where $A=2^{r(D+2\delta)}$ and the numbers $t_\ell\in[0,1]$ are
the same for all users. Receiver $j$ sees $A\sum_\ell t_\ell Y_j^{(\ell)}+Z_j$. Let $\T_j$ be a
set of at most $2^{r(D+\delta)}$ words that contains $Y_j^r=(Y_j^{(1)},\dots,Y_j^{(r)})$ with
probability tending to one. Choose the $t_\ell$ uniformly and independently.
For distinct integer words $y,y'$ pick $\ell$ with $y_\ell\ne y'_\ell$ and condition on the
other coefficients. Then $t_\ell$ must lie in an interval of length at most $2\eta/A$ for
$|A\sum_\ell t_\ell(y_\ell-y'_\ell)|\le\eta$. With $\eta=2^{r\delta/2}$ the expected number of
words of $\T_j$ other than the true one whose images under $y\mapsto A\sum_\ell t_\ell y_\ell$ lie within $\eta$ of its image is at most
\[
 2^{r(D+\delta)}\cdot2^{1+r\delta/2-r(D+2\delta)}=2^{1-r\delta/2}.
\]
The noise exceeds $\eta/2$ with vanishing probability. So with probability $1-o(1)$ the true word is the only one in $\T_j$ whose image is within
$\eta/2$ of the observation. Fix
coefficients that achieve this for all $j$, and let $\hat Y_j$ be the decoded word. By Fano's
inequality
\[
 I(X_j^r;\hat Y_j)\ge I(X_j^r;Y_j^r)-H(Y_j^r\mid\hat Y_j)\ge rI(X_j;Y_j)-o(r).
\]
The random coding argument of Lemma~\ref{noise}, with the finite channels
$X_j^r\to\hat Y_j$, gives codes with rates $rI(X_j;Y_j)-o(r)$ bits per channel use. Every input has
magnitude at most $ArC$ for a constant $C\ge1$, so the power is at most $P_r=(ArC)^2$ and
$\frac12\log P_r=r(D+2\delta)+O(\log r)$. Since $\log P_{r+1}/\log P_r\to1$, using
the largest $r$ with $P_r\le P$ covers all large $P$. Now let $\delta\to0$.

\emph{From $\FF_p$ to integers.} Take a code over $\FF_p$ of length $N$ for $G$, with
rates close to $d$. Represent each codeword by
integers in $[0,p-1]$. The integer outputs $Y_j'$ determine the outputs over $\FF_p$, so by Fano's inequality
$I(X_j;Y_j')\ge I(M_j;Y_j)\ge(1-\mathbf e)\log|\M_j|-1$. Each letter of $Y'_j$ has at most $|\mathcal U|p$ values, so $H(Y'_j)\le D=N\log(|\mathcal U|p)$. By
the first part, and closedness as $N\to\infty$, the vector $d\log p/\log(|\mathcal U|p)$ lies in $\D_\RR(G)$.
Let $p\to\infty$ along the given primes.

\emph{Complex channels.} Send two independent real codewords of power $P$, scaled by $1/\sqrt2$, in the real and imaginary parts. After scaling each
received part by $\sqrt2$, this is two uses of the real channel with power $P$ and noise of variance one. The rate is
$2\cdot\frac12\log P=\log P$ times the real degrees of freedom.
\end{proof}

\topic{Convexity}
The region $\D(G)$ is convex in every model. This is not needed for the other proofs, but it justifies the word face. Over $\FF_p$ let $Y_j$ be the
outputs for inputs as in Lemma~\ref{noise}. Every $d\in\D_p(G)$ is a limit of
vectors that are at most $(I(X_j;Y_j)/(N\log p))_j$, with codewords as inputs, by Fano's inequality. Concatenating $k_1$ independent copies of one input
law with $k_2$ of another adds the informations and the lengths. This gives all convex combinations in the limit.

Over $\RR$ take a code of length $T$ and power $P\ge1$. Let $X_j'$ be the integer part of $X_j$, coordinate by coordinate, and
$Y_j'=X'_j+\sum_{i\to j}X'_i$. Since $X'_j$ is a function of $M_j$ and the other inputs are independent of it, $I(M_j;Y'_j)=I(X'_j;Y'_j)$. Hence
\[
 I(M_j;Y_j)\le I(X'_j;Y'_j)+I(M_j;Y_j\mid Y'_j)\le I(X_j';Y_j')+O(T).
\]
Indeed $Y_j-Y'_j$ has second moment at most $|\mathcal U|^2+1$ in each coordinate, and given all messages it still contains the noise $Z_j$. So the last
term is at most $\frac T2\log(|\mathcal U|^2+1)$. The integer vector $Y_j'$ has average second moment $O(P)$, so
$H(Y'_j)\le T(s+O(1))$. As $s\to\infty$, every $d\in\D_\RR(G)$ is therefore a limit of vectors that are at most $(I(X'_j;Y'_j)/D)_j$, where the $X'_j$ are
independent integer vectors with finitely many values and $H(Y_j')\le D$ for all $j$. Conversely all such vectors are in $\D_\RR(G)$ by the first
part of the proof above. Concatenation adds the informations and the bounds $D$, which gives convexity. Over $\CC$ treat the real and imaginary parts as $2T$
real coordinates. The same argument gives the same set of limits, so $\D_\CC(G)=\D_\RR(G)$.

\section{One observation for all receivers}\label{converse}
For the upper bounds we use one signal from which every receiver could decode, given enough side information.
This is the standard bridge to index coding \cite[Theorem 4.1]{Jafar}. We need it as a
statement about set functions. For a set function $\rho$ write $\rho(A\mid B)=\rho(A\cup B)-\rho(B)$.

\begin{lemma}\label{common}
Let $d\in\D(G)$ and let $\mathcal U$ be the set of users. There is a monotone submodular $\rho:2^{\mathcal U}\to\RR$ with $\rho(\varnothing)=0$
and $\rho(\mathcal U)\le1$ such that
\begin{enumerate}\setlength{\itemsep}{1pt}
\item[(a)] $\rho(j\mid I)=d_j$ for every user $j$ and every set $I$ of users heard by receiver $j$,
\item[(b)] for disjoint $A,B\subseteq\mathcal U$ the function
$f(S)=\sum_{j\in S}d_j+\rho(A\cup(B\nn S))-\rho(A\cup B)$ on subsets $S$ of $B$ lies in $\Ent_{|B|}$.
\end{enumerate}
\end{lemma}
\begin{proof}
Take codes with rates tending to $d$ exactly, and put $\Omega=\sum_jX_j+Z$ with $Z$ distributed
as the noise at one receiver (absent over $\FF_q$). For $S\subseteq\mathcal U$ let
\[
 \rho_T(S)=\frac{I(M_S;\Omega\mid M_{\mathcal U\nn S})}{Ts}
 =\frac{1}{Ts}\Bigl[\sum_{j\in S}H(M_j)-H(M_{\mathcal U}\mid\Omega)+H(M_{\mathcal U\nn S}\mid\Omega)\Bigr].
\]
The second form holds because the messages are independent, and shows that $\rho_T$ is submodular. The chain rule shows that it is monotone. We have $\rho_T(\mathcal U)\le1+o(1)$, since
the sum of all inputs has power at most $|\mathcal U|^2P$ and $\log(1+|\mathcal U|^2P)/\log P\to1$.

Suppose receiver $j$ hears exactly $I_j$. Given the messages outside $I_j\cup\{j\}$, subtract
the corresponding signals from $\Omega$. What is left has the same law as $Y_j$ given all the messages, so
$M_j$ can be decoded with the original error. Since
$\rho_T(j\mid I_j)=I(M_j;\Omega\mid M_{\mathcal U\nn(I_j\cup j)})/(Ts)$, Fano's inequality gives
\[
 (1-\mathbf e)H(M_j)-1\le Ts\,\rho_T(j\mid I_j)\le Ts\,\rho_T(j)\le H(M_j).
\]
So both $\rho_T(j\mid I_j)$ and $\rho_T(j)$ tend to $d_j$. By submodularity $\rho_T(j\mid I)$ lies between them for $I\subseteq I_j$.

For (b), put $R=\mathcal U\nn(A\cup B)$. The formula for $\rho_T$ gives
\[
 \frac1{Ts}\sum_{j\in S}H(M_j)+\rho_T(A\cup(B\nn S))-\rho_T(A\cup B)
 =\frac{H(M_S\mid\Omega,M_R)}{Ts}.
\]
The right side is a nonnegative multiple of an average of entropy vectors of $M_B$, one for each value of
$(\Omega,M_R)$. It lies in $\Ent_{|B|}$ because that set is a closed convex cone, as we recall below.
Pass to a subsequence along which all $\rho_T(S)$ converge.
\end{proof}

\topic{The cone $\Ent_n$}
That $\Ent_n$ is a closed convex cone is due to Zhang and Yeung \cite{ZY}. It is closed under
addition, since entropies of independent pairs add. For scaling, let $W$ have entropy vector
$h$ and $t>0$. Take $k\ge t$ independent copies of $W$ and a switch that reveals them all
with probability $t/k$ and otherwise replaces them by a constant.
Each joint entropy is $th(S)$ up to the entropy of the switch, which tends to zero as $k\to\infty$.

\topic{Two consequences}
List users $c_1,\dots,c_k$ so that each hears all earlier ones, or each hears all
later ones. Adding them one at a time, (a) gives
\begin{equation}\label{clique}
 \rho(\{c_t:t\in S\})=\sum_{t\in S}d_{c_t}\quad(S\subseteq\{1,\dots,k\}),\qquad \sum_td_{c_t}\le1 .
\end{equation}
In particular $d_i+d_j\le1$ whenever an arc joins $i$ and $j$. We say that $\rho$ is
\emph{modular} on such a list $C$. If $v\notin C$ and $J,J'\subseteq C$, then
\begin{equation}\label{meet}
 \rho(v\mid J\cap J')\le \rho(v\mid J)+\rho(v\mid J').
\end{equation}
Indeed submodularity for $J\cup v$ and $J'\cup v$, minus the modular identity for $J$ and $J'$, gives this with
the nonnegative term $\rho(v\mid J\cup J')$ added on the left.

\section{The network}\label{network}
Fix a balanced integer form $\Phi$ on $N=\{1,\dots,n\}$, $n\ge2$. Write
$f(i\mid S)=f(S\cup i)-f(S)$.

\begin{lemma}\label{paths}
There are integers $c>0$ and $m_e>0$, for $e=(S,i)$ in a finite set $E$ of pairs with
$i\notin S\subset N$, such that
\begin{equation}\label{form}
 \Phi(f)=cf(N)-\sum_{e=(S,i)\in E}m_ef(i\mid S),\qquad \sum_{(S,i)\in E}m_{(S,i)}=c
 \quad\text{for each }i\in N .
\end{equation}
\end{lemma}
\begin{proof}
For a term $af(S)$ with $a>0$, write $f(S)=f(N)-\sum f(i\mid S')$, summing along a path that adds the
elements of $N\nn S$ one at a time. For a term $-af(S)$ with $a>0$, write
$-f(S)=-\sum f(i\mid S')$ along a path from $\varnothing$ to $S$. Collect terms. If $c=0$, then no coefficient $a_S$ with
$S\ne\varnothing$ is positive, so balance forces $\Phi=0$. Recall that the empty set does not occur, as $f(\varnothing)=0$. In that case add $f(N)$ minus the increments along a full
path, which is zero. For the last claim evaluate at $f(S)=|S\cap\{i\}|$. The left side is zero by balance.
\end{proof}

For $e=(S,i)$ put $T_e=N\nn(S\cup i)$. Let $a=n^2c$. The users, the complete lists of what their
receivers hear, and the weights are as follows.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
User & Receiver hears & Weight\\
\midrule
$X$ & nothing & $c$\\
$P_i$, $i\in N$ & $P_j$ for $j<i$ & $a$\\
$V_e$, $e=(S,i)\in E$ & $X$ and $P_j$ for $j\in S$ & $m_e$\\
$Q_i$, $i\in N$ & $Q_j$ for $j<i$, $P_j$ for $j\ne i$, and $V_{(S,j)}$ for $j\ne i$ & $a$\\
\bottomrule
\end{tabular}
\end{center}
Call this graph $G$ and its weights $w$ (Figure~\ref{groups}). The order $X,P,V,Q$ shows that $G$ is acyclic. Put
$K=c+2a$.

\begin{figure}[t]
\centering
\begin{tikzpicture}[>={Stealth[length=2.4mm]},line width=.6pt,
 box/.style={draw,rounded corners=2pt,minimum height=9mm,minimum width=27mm,inner sep=4pt}]
\node[box] (X) at (0,0) {$X$};
\node[box] (P) at (0,-3) {$P_1,\dots,P_n$};
\node[box] (V) at (5,0) {$V_{(S,i)}$};
\node[box] (Q) at (10,-3) {$Q_1,\dots,Q_n$};
\draw[->] (X)--node[above]{\small always}(V);
\draw[->] (P)--node[above left=-2pt]{\small $P_j$, $j\in S$}(V);
\draw[->] (P)--node[below]{\small $P_j\to Q_i$, $j\ne i$}(Q);
\draw[->] (V)--node[above right=-2pt]{\small $V_{(S,i)}\to Q_j$, $j\ne i$}(Q);
\draw[->] ([xshift=-4mm]P.south) to[out=-110,in=-70,looseness=5] node[below]{\small $P_j\to P_i$, $j<i$} ([xshift=4mm]P.south);
\draw[->] ([xshift=-4mm]Q.south) to[out=-110,in=-70,looseness=5] node[below]{\small $Q_j\to Q_i$, $j<i$} ([xshift=4mm]Q.south);
\end{tikzpicture}
\caption{The four groups of users in $G$ and every interfering link between them. No two $V$ users
interfere. Reversing the links turns every arrow around.}\label{groups}
\end{figure}

\begin{lemma}\label{free}
The largest weight of an interference-free set is $K$.
\end{lemma}
\begin{proof}
The set $\{X,P_1,Q_1\}$ is interference-free and has weight $K$. Any interference-free set has at most
one $P$ and at most one $Q$. If it contains $X$ it has no $V$, so its weight is at most $c+2a$. If it contains
$Q_i$ but not $X$, its $V$ users all have last index $i$, with total weight at most $c$ by \eqref{form}. If it
contains neither $X$ nor any $Q$, its weight is at most $a+nc\le K$.
\end{proof}

Write $x,p_i,v_e,q_i$ for the coordinates of a rate vector $d$. In both directions the $P$ users form a list as in
\eqref{clique}, and so do the $Q$ users. Let $\rho$ come from Lemma~\ref{common}. For $J\subseteq N$ write
$P_J=\{P_j:j\in J\}$ and $Q_J=\{Q_j:j\in J\}$, and put
\[
 \lambda=1-\sum_ip_i\ge0,\qquad \delta=1-\sum_iq_i\ge0 .
\]

\begin{proposition}[Forward bound]\label{forward}
Every $d\in\D(G)$ has $w\cdot d\le K+L(\Phi\du)$.
\end{proposition}
\begin{proof}
Receiver $Q_j$ hears $P_{N\nn j}$, so $\eta_j=1-q_j-\sum_{i\ne j}p_i\ge0$. If $e=(S,i)$ and $j\ne i$, it also hears $V_e$, so
$q_j+\rho(V_e\cup P_{N\nn j})\le1$ and hence $\rho(V_e\mid P_{N\nn j})\le\eta_j$. The sets $N\nn j$ with $j\ne i$ meet
in $\{i\}$. There is at least one of them because $n\ge2$. So \eqref{meet} gives
\begin{equation}\label{fwdV}
 \rho(V_e\mid P_i)\le\sum_{j\ne i}\eta_j .
\end{equation}
Apply Lemma~\ref{common}(b) with $A=\{X\}$ and $B=P_N$. The function
\[
 g(S)=\sum_{j\in S}p_j+\rho(X\cup P_{N\nn S})-\rho(X\cup P_N)
\]
is in $\Ent_n$. By monotonicity $g(j)\le p_j$, so $\sum_jg(j)\le1$. Also $g(N)=\sum_jp_j+x-\rho(X\cup P_N)\ge x-\lambda$.
For $e=(S,i)$ we have $N\nn T_e=S\cup i$, so
$g(i\mid T_e)=p_i-\rho(P_i\mid X\cup P_S)$. Receiver $V_e$ hears $X$ and $P_S$. Therefore
\begin{align*}
 v_e&=\rho(V_e\mid X\cup P_S)\le \rho(P_i\mid X\cup P_S)+\rho(V_e\mid X\cup P_S\cup P_i)\\
 &\le \rho(P_i\mid X\cup P_S)+\rho(V_e\mid P_i)\le p_i-g(i\mid T_e)+\sum_{j\ne i}\eta_j .
\end{align*}
Sum with the weights $m_e$. By \eqref{form}, $\sum_em_ep_i=c(1-\lambda)$, and each $\eta_j$ gets total coefficient
$(n-1)c$. Since $\sum_j\eta_j=\delta+(n-1)\lambda$,
\begin{equation}\label{fwdsum}
\begin{aligned}
 w\cdot d\le{}&c(g(N)+\lambda)+a(1-\lambda)+a(1-\delta)+c(1-\lambda)\\
 &-\sum_em_eg(i\mid T_e)+(n-1)c\bigl[\delta+(n-1)\lambda\bigr].
\end{aligned}
\end{equation}
The terms in $\lambda$ and $\delta$ add up to $[(n-1)^2c-a]\lambda+[(n-1)c-a]\delta\le0$. Finally
$g\du(N)=\sum_ig(i)-g(N)$ and $g\du(i\mid S)=g(i)-g(i\mid T_e)$, so \eqref{form} gives
\begin{equation}\label{dualvalue}
 \Phi(g\du)=-cg(N)+\sum_em_eg(i\mid T_e).
\end{equation}
Hence $w\cdot d\le2a+c-\Phi(g\du)\le K+L(\Phi\du)$.
\end{proof}

\begin{proposition}[Reverse bound]\label{backward}
Every $d\in\D(\rev)$ has $w\cdot d\le K+L(\Phi)$.
\end{proposition}
\begin{proof}
In $\rev$, receiver $X$ hears all $V$ users, $P_j$ hears $Q_{N\nn j}$ and every $V_{(S,i)}$ with $j\in S$, and
$V_{(S,i)}$ hears $Q_{N\nn i}$. Let $e=(S,i)$. For $j\in S$,
\[
 \eps_j=1-p_j-\sum_{k\ne j}q_k\ge0\qquad\text{and}\qquad \rho(V_e\mid Q_{N\nn j})\le\eps_j .
\]
The first inequality holds for all $j\in N$. Also $\rho(V_e\mid Q_N)\le1-\sum_kq_k=\delta$. The intersection of $N$
with the sets $N\nn j$, $j\in S$, is $N\nn S=T_e\cup i$. By \eqref{meet},
\begin{equation}\label{revV}
 \rho(V_e\mid Q_{T_e\cup i})\le\delta+\sum_{j\in S}\eps_j .
\end{equation}
Also $\rho(V_e\mid Q_{T_e})=v_e$ by Lemma~\ref{common}(a), since $T_e\subseteq N\nn i$.

Let $A$ be the set of all $V$ users and apply Lemma~\ref{common}(b) with $B=Q_N$. Then
\[
 f(S)=\sum_{j\in S}q_j+\rho(A\cup Q_{N\nn S})-\rho(A\cup Q_N)
\]
is in $\Ent_n$ with $\sum_jf(j)\le\sum_jq_j\le1$. Since $\rho(A\cup Q_N)\ge\sum_jq_j$ and receiver $X$ hears $A$,
$f(N)\le \rho(A)\le1-x$. By submodularity, modularity on the $Q$ users and \eqref{revV},
\begin{align*}
 f(i\mid S)&=q_i-\rho(Q_i\mid A\cup Q_{T_e})\ge q_i-\rho(Q_i\mid V_e\cup Q_{T_e})\\
 &=\rho(V_e\mid Q_{T_e})-\rho(V_e\mid Q_{T_e\cup i})\ge v_e-\delta-\sum_{j\in S}\eps_j .
\end{align*}
Sum with the weights $m_e$. The coefficient of $\delta$ is $nc$. The coefficient of $\eps_j$ is at most $(n-1)c$, since
pairs with last index $j$ do not contribute. As $\sum_j\eps_j=\lambda+(n-1)\delta$, the total error is at most
\[
 nc\delta+(n-1)c\bigl[\lambda+(n-1)\delta\bigr]\le n^2c(\lambda+\delta)=a(\lambda+\delta).
\]
Therefore
\[
 w\cdot d\le c(1-f(N))+a(1-\lambda)+a(1-\delta)+\sum_em_ef(i\mid S)+a(\lambda+\delta)=K-\Phi(f),
\]
and $-\Phi(f)\le L(\Phi)$.
\end{proof}

\begin{proposition}[Forward code]\label{code}
Let $g\in\Ent_n$ and $b_i\ge g(i)$ with $\sum_ib_i=1$. For every prime $p$ the vector
\begin{equation}\label{rates}
 x=g(N),\qquad p_i=q_i=b_i,\qquad v_e=b_i-g(i\mid T_e)\quad(e=(S,i))
\end{equation}
lies in $\D_p(G)$. It therefore lies in $\D(G)$ in every model, and $w\cdot d=K-\Phi(g\du)$.
\end{proposition}
\begin{proof}
Split each block into $n$ parts of lengths $N_1,\dots,N_n$. Transmitter $X$ sends a random word
$(U_1,\dots,U_n)$ with arbitrary joint law, $U_i\in\FF_p^{N_i}$ in part $i$. Each of $P_i$, $Q_i$ and $V_{(S,i)}$
sends independent uniform symbols in part $i$ and zero elsewhere. We compute the mutual informations of
Lemma~\ref{noise}, in units of $\log p$.
\begin{itemize}\setlength{\itemsep}{1pt}
\item Receiver $X$ hears no interference and gets $H(U_N)$.
\item Receivers $P_i$ and $Q_i$ hear nothing in part $i$ except their own signal. For $Q_i$ note that it does not
hear $X$, and hears only $V$ users with another last index. They get $N_i$.
\item Receiver $V_{(S,i)}$ sees $U_j$ for $j\in T_e$, and $U_i$ plus its own signal in part $i$. In the parts $j\in S$ the
uniform signal of $P_j$ hides $U_j$ completely (Figure~\ref{blocks}). It gets $N_i-H(U_i\mid U_{T_e})$.
\end{itemize}
Now let $W$ be an $n$-tuple with $|H(W_S)-g(S)|<\tau$ for all $S$. Take $l$ independent copies and let $U_i$ be a
function of $W_i^l$ into $\FF_p^{N_i}$, $N_i=\lceil(b_i+2\tau)l/\log p\rceil$. Since $b_i+2\tau>H(W_i)+\tau$, for large $l$ the function
can be injective on a set of typical words of probability $1-o(1)$. Then by Fano's inequality
$H(U_S)=lH(W_S)+o(l)$ in bits for every $S$. Divide by the total length, which is $(1+2n\tau)l/\log p+O(1)$. As
$l\to\infty$ and then $\tau\to0$, the normalised informations tend to \eqref{rates}. So \eqref{rates} is in
$\D_p(G)$, and Lemma~\ref{lift} covers the Gaussian models. The weighted sum is
$cg(N)+2a+c\sum_ib_i-\sum_em_eg(i\mid T_e)$, and \eqref{dualvalue} applies.
\end{proof}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=24mm,y=8mm,line width=.5pt]
\foreach \k in {1,...,4} \node at (\k-.5,1.45) {\small part \k};
\foreach \k in {1,...,4} {\draw (\k-1,.5) rectangle (\k,1.1); \node at (\k-.5,.8) {\small $U_\k$};}
\node[left] at (-.08,.8) {\small from $X$};
\foreach \k in {1,...,4} \draw (\k-1,-.5) rectangle (\k,.1);
\fill[black!22] (1,-.5) rectangle (2,.1); \draw (1,-.5) rectangle (2,.1);
\node at (1.5,-.2) {\small uniform}; \node[left] at (-.08,-.2) {\small from $P_2$};
\foreach \k in {1,...,4} \draw (\k-1,-1.5) rectangle (\k,-.9);
\draw[line width=1.1pt] (2,-1.5) rectangle (3,-.9);
\node at (2.5,-1.2) {\small message}; \node[left] at (-.08,-1.2) {\small own signal};
\node at (.5,-2.1) {\small $U_1$ clear}; \node at (1.5,-2.1) {\small hidden};
\node at (2.5,-2.1) {\small own $+\,U_3$}; \node at (3.5,-2.1) {\small $U_4$ clear};
\node[left] at (-.08,-2.1) {\small receiver sees};
\end{tikzpicture}
\caption{The receiver of $V_{(S,i)}$ for $n=4$, $S=\{2\}$, $i=3$. Its rate loses
exactly $H(U_3\mid U_1,U_4)$, a conditional entropy of the single word sent by $X$.}\label{blocks}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{transfer}]
The maximum in \eqref{L} is over a compact set. Take $g$ attaining $L(\Phi\du)$ and any $b$ as in
Proposition~\ref{code}. With Proposition~\ref{forward} this gives the first equation. The second follows from
Proposition~\ref{backward}, Lemma~\ref{free} and activation of an interference-free set.
\end{proof}

\topic{The smallest case}
Let $n=2$ and $\Phi(h)=-I(1;2)=h(12)-h(1)-h(2)$. Then $c=1$, $a=4$ and $K=9$. There are seven users, $X$, $P_1$, $P_2$, $V_{(\varnothing,1)}$, $V_{(\varnothing,2)}$, $Q_1$ and $Q_2$. The form is its own dual and $L(\Phi)=\frac12$. In the forward code $X$ sends the same
uniform word in both halves, $V_{(\varnothing,1)}$ learns it from the second half and subtracts it in the first, and every user gets rate
$\frac12$. The weighted total is $9\frac12$, above the scheduling value $9$. This code can be linear, so by Lemma~\ref{linear} below the
reversed network attains $9\frac12$ too. To separate the two directions we need an
inequality with an invalid dual.

\section{Removing the weights}\label{weights}
Let $G$ be any graph, and let $A$ be a list of $k$ of its users. An \emph{attachment} on $A$ consists of $k$ new users
$W_i$, $i\in A$, and $k-1$ new users $T_1,\dots,T_{k-1}$. Receiver $W_i$ hears only transmitter $i$, and each
$T_j$ hears all $k$ of the $W$ users and nothing else. No old receiver hears a new user.

\begin{lemma}\label{attach}
Let $G^+$ be $G$ with finitely many attachments, on lists $A_1,A_2,\dots$ that may overlap.
\begin{enumerate}\setlength{\itemsep}{1pt}
\item[(a)] If $d\in\D(G^+)$ or $d\in\D((G^+)^{\mathrm{rev}})$, the rates of the new users of an attachment on $A$, $|A|=k$, sum to at
most $k-\max_{i\in A}d_i$. If $k\ge2$, all $d_i$ with $i\in A$ equal $y$ and the sum equals $k-y$, then every $W_i$ has rate $1-y$ and every $T_j$ has rate $y$.
\item[(b)] If $d\in\D_p(G)$ for a prime $p$, then $d$, extended by the rates $1-\max_{A}d$ for the $W$ users and
$\max_Ad$ for the $T$ users of each attachment, lies in $\D_p(G^+)$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Let $\omega_i,t_j$ be the new rates. Arcs give $\omega_i\le1-d_i$ and $t_j\le1-\max_i\omega_i$ in both directions. So
\[
 \sum_i\omega_i+\sum_jt_j\le(k-1)+\sum_i\omega_i-(k-1)\max_i\omega_i\le(k-1)+\min_i\omega_i\le k-\max_{i\in A}d_i .
\]
In the case of equality $\min_i\omega_i=1-y$, so all $\omega_i=1-y$. Then each $t_j\le y$ and the $t_j$ sum to $(k-1)y$.

(b) Take codes for $G$ over $\FF_p$ of length $N\to\infty$ with rates tending to $d$. Fix $\tau>0$. For an
attachment on $A$ put $\mu=\max_Ad$ and $u=\max(0,\lfloor N(1-\mu-\tau)\rfloor)$, and choose a random $u$-dimensional subspace $U$ of
$\FF_p^N$ with a complement $U'$. Let old users send uniformly random codewords, let the $W$ users of this attachment send independent
uniform vectors in $U$, and the $T$ users independent uniform vectors in $U'$. We apply Lemma~\ref{noise} to these inputs.

Old receivers hear nothing new, so by Fano's inequality their informations are at least $(1-\mathbf e)\log|\M_i|-1$. A $T$ user sees its
own vector plus an element of $U$, and recovers the vector modulo $U$. It gets $N-u$ symbols. For a $W$ user hearing $X_i$,
\[
 H(W_i+X_i)-H(X_i)=u\log p+H(X_i\bmod U)-H(X_i)=u\log p-H(X_i\mid X_i\bmod U).
\]
If $u>0$, a fixed nonzero vector lies in $U$ with probability at most $p^{u-N}$. There are at most $p^{N(\mu+o(1))}$ codewords of user $i$,
so given the true one, another lies in the same coset of $U$ with probability at most $p^{-N(\tau-o(1))}$. Some choice of $U$ makes the
average of this probability over codewords tend to zero for all $i\in A$. Then $H(X_i\mid X_i\bmod U)=o(N)$ by Fano's inequality. It is zero if $u=0$. Divide by $N\log p$, let
$N\to\infty$ and then $\tau\to0$.
\end{proof}

Given $G$ with positive integer weights $w$ and an integer $m\ge\max(2,\max_iw_i)$, let $H=H(G,w,m)$ consist of
$m$ disjoint copies of $G$ with, for every user $i$ of $G$, $m-w_i$ attachments on the list of its $m$ copies. Put
$J=m\sum_i(m-w_i)$. If $G$ is acyclic, so is $H$.

\begin{proposition}\label{remove}
Write $\alpha_w(G)$ for the largest weight of an interference-free set of $G$.
\begin{enumerate}\setlength{\itemsep}{1pt}
\item[(a)] $\Sigma(H)\le J+\max_{\D(G)}w\cdot d$ and $\Sigma(H^{\mathrm{rev}})\le J+\max_{\D(\rev)}w\cdot d$.
\item[(b)] If $d\in\D_p(G)$ for every prime $p$, then $\Sigma(H)\ge J+w\cdot d$ in every model.
\item[(c)] $\alpha(H)=J+\alpha_w(G)$.
\end{enumerate}
\end{proposition}
\begin{proof}
(a) Let $y_{i\kappa}$ be the rate of copy $\kappa$ of user $i$. By Lemma~\ref{attach}(a) the total is at most
\begin{equation}\label{average}
 \sum_{i,\kappa}y_{i\kappa}+\sum_i(m-w_i)\bigl(m-\max_\kappa y_{i\kappa}\bigr)
 \le J+\frac1m\sum_{\kappa}\sum_iw_iy_{i\kappa},
\end{equation}
since the maximum is at least the average. By Lemma~\ref{restrict} each vector $(y_{i\kappa})_i$ is in the region of $G$, or of $\rev$.

(b) Use $d$ with independent messages on every copy, and Lemma~\ref{attach}(b). The total is
$m\sum_id_i+\sum_i(m-w_i)(m-d_i)=J+w\cdot d$. Use Lemma~\ref{lift} for Gaussian channels.

(c) The indicator vector of an interference-free set satisfies the conflicts $y_i+y_j\le1$ used in (a), and its restriction to
each copy is the indicator of an interference-free set of $G$. So \eqref{average} gives $\alpha(H)\le J+\alpha_w(G)$. Conversely let $I$
be an interference-free set of $G$ of weight $\alpha_w(G)$. Take all its copies. On each attachment for $i\in I$ take the $m-1$ users $T_j$, and
for $i\notin I$ the $m$ users $W$. This set is interference-free, of size
$m|I|+\sum_{i\in I}(m-w_i)(m-1)+\sum_{i\notin I}(m-w_i)m=J+\sum_{i\in I}w_i$.
\end{proof}

\section{An explicit example}\label{example}
For five variables $A,B,C,D,E$ let
\[
 \Phi=I(A;B|C)+I(A;B|D)+I(C;D)-I(A;B)+I(A;B|E)+I(A;E|B)+I(B;E|A).
\]
It is balanced, since every conditional mutual information is. Makarychev, Makarychev, Romashchenko and
Vereshchagin \cite{MMRV} proved that $\Phi\ge0$ for all random variables. Here is a short proof, for completeness.

\begin{lemma}\label{mmrv}
$\Phi(h)\ge0$ for every $h\in\Ent_5$.
\end{lemma}
\begin{proof}
It is enough to treat an actual tuple. The terms with $E$ depend only on the law of $(A,B,E)$. So we may replace $E$ by a
variable with the same conditional law given $(A,B)$, chosen conditionally independent of $(C,D)$. Then
$H(E|ABCD)=H(E|ABC)=H(E|ABD)=H(E|AB)$. Call this number $\theta$ and put $u(Z)=H(E|Z)-\theta\ge0$ for sets $Z\subseteq\{A,B,C,D\}$. For any $Y,Y'$ and $Z$,
\[
 H(E|YZ)+H(E|Y'Z)-H(E|Z)+I(Y;Y'|Z)=H(E|YY'Z)+I(Y;Y'|EZ)\ge\theta .
\]
This gives $u(\varnothing)\le u(C)+u(D)+I(C;D)$. It also gives $u(C)\le u(AC)+u(BC)+I(A;B|C)\le u(A)+u(B)+I(A;B|C)$, and the same with $D$ for $C$. Hence
\[
 u(\varnothing)\le2u(A)+2u(B)+I(A;B|C)+I(A;B|D)+I(C;D).
\]
Now $u(A)=I(B;E|A)$ and $u(B)=I(A;E|B)$. Moreover $u(\varnothing)=I(AB;E)$, which gives
$I(A;B)-I(A;B|E)=I(A;E)-I(A;E|B)=u(\varnothing)-u(A)-u(B)$. Substitute for $u(\varnothing)$.
\end{proof}

\topic{The dual fails}
The following law is Kaced's \cite[\S III]{Kaced} with its parameter equal to $1/16$. Let $A,B$ be independent fair bits and let $E$ be an independent bit
with $\Pr(E=0)=\frac14$. Put $C=1$ exactly when $(A,B,E)=(0,1,0)$, and $D=1$ exactly when $(A,B,E)=(1,0,0)$. Let $h$ be its entropy vector.
From \eqref{dual}, the dual of $I(Y;Y'|Z)$ is $I(Y;Y'|Z')$, where $Z'$ consists of the variables outside $Y,Y',Z$. So
\begin{align*}
 \Phi(h\du)&=I(A;B|DE)+I(A;B|CE)+I(C;D|ABE)-I(A;B|CDE)\\
 &\quad+I(A;B|CD)+I(A;E|CD)+I(B;E|CD)\\
 &=I(C;D|AE)+I(C;D|BE)+I(A;B|E)-I(C;D|E)\\
 &\quad+I(A;B|CD)+I(A;E|CD)+I(B;E|CD).
\end{align*}
The second equality follows by expanding the four terms of the first line, and the four terms that replace them, into entropies. Given $A$ one of $C,D$ is constant, and likewise given $B$. So the first two terms
vanish. The third vanishes by independence. Given $C=D=0$, the pair $(A,B)$ takes the values $00,01,10,11$ with weights proportional to $1,0,0,1$ if $E=0$ and
$1,1,1,1$ if $E=1$. In both cases $A$ is fair, and so is $B$. If $C=1$ or $D=1$ then $A,B,E$ are all determined. So the last two terms vanish as well.
With $H_2$ the binary entropy function,
\[
 I(C;D|E)=\tfrac14\bigl(2H_2(\tfrac14)-\tfrac32\bigr),\qquad I(A;B|CD)=\tfrac78\bigl(1-H_2(\tfrac47)\bigr).
\]
For the second, $C=D=0$ has probability $\frac78$, and there $(A,B)$ has weights $4,3,3,4$. Using $H_2(\frac14)=2-\frac34\log3$ and
$H_2(\frac47)=\log7-\frac87-\frac37\log3$,
\begin{equation}\label{gap}
 \Phi(h\du)=\tfrac18\log\frac{2^{10}\,3^6}{7^7}=-\tfrac18\log\frac{823543}{746496}=-0.01771\ldots
\end{equation}
The single entropies of this law sum to $2+H_2(\frac14)+2H_2(\frac1{16})=3.4858\ldots$. Dividing $h$ by this sum makes it
feasible in \eqref{L}, so
\begin{equation}\label{size}
 L(\Phi\du)\ge\frac{0.01771}{3.4859}>\frac1{200}.
\end{equation}
Dividing by $5$ instead, as if each variable had one full bit, would give the smaller value $0.0035$. Either way this is a lower bound from one law. We do not know $L(\Phi\du)$. The four-variable law reported in \cite{WLK} might give a smaller network.

\topic{Linear schemes}
A linear scheme over a field $F$ on $k$ channel uses assigns to each user a subspace $U_j\subseteq F^k$ with
$U_j\cap\sum_{i\to j}U_i=\{0\}$, and has rates $d_j=\dim U_j/k$. For Gaussian channels $F$ is $\RR$ or $\CC$. In the finite-field model $F$ is $\FF_q$.

\begin{lemma}\label{linear}
The rates of a linear scheme on $G$ lie in $\D(G)$ and are also those of a linear scheme on $\rev$.
\end{lemma}
\begin{proof}
Let the columns of $E_j$ be a basis of $U_j$. Choose $D_j$ with $D_jE_j=I$ and $D_jE_i=0$ for $i\to j$. Sending $E_js_j$ and applying
$D_j$ leaves $s_j$, plus noise whose covariance does not depend on $P$. Independent coding on each coordinate of $s_j$ gives the rates. In $\rev$ use the column
space of $D_j^{\mathsf T}$ for user $j$. Then $E_j^{\mathsf T}D_j^{\mathsf T}=I$, and $E_i^{\mathsf T}D_j^{\mathsf T}=(D_jE_i)^{\mathsf T}=0$ for $i\to j$. These are the decoding conditions at
receiver $i$ of $\rev$.
\end{proof}

This is Jafar's argument \cite[Theorem 4.15]{Jafar}.

\begin{proof}[Proof of Theorem~\ref{main}]
Apply Theorem~\ref{transfer} to $\Phi$, and then Proposition~\ref{remove} with $m=\max_iw_i$. By Lemma~\ref{mmrv}, $L(\Phi)=0$. So
$\Sigma(H^{\mathrm{rev}})\le J+K=\alpha(H)$, and equality holds because $\alpha(H^{\mathrm{rev}})=\alpha(H)$ is always attained. The optimal points of Proposition~\ref{code} lie
in $\D_p(G)$ for every $p$, so $\Sigma(H)=J+K+L(\Phi\du)$. This exceeds $\alpha(H)$ by more than $1/200$ by \eqref{size}. By Lemma~\ref{linear} a linear scheme
on $H$ has total at most $\Sigma(H^{\mathrm{rev}})=\alpha(H)$. The same then holds for time sharing between linear schemes, and for limits.
\end{proof}

\topic{The sizes}
One choice of paths in Lemma~\ref{paths} gives $c=11$ and the following 20 pairs, where $S|i\colon m$ stands for $m_{(S,i)}=m$.
\begin{center}
\small
\begin{tabular}{@{}l@{\quad}l@{}}
$\varnothing|A\colon7$ & $BC|A\colon1$,\quad $BD|A\colon1$,\quad $BE|A\colon2$\\
$\varnothing|B\colon2$ & $A|B\colon5$,\quad $AC|B\colon1$,\quad $AD|B\colon1$,\quad $AE|B\colon2$\\
$\varnothing|C\colon1$ & $AB|C\colon4$,\quad $ABD|C\colon2$,\quad $ABE|C\colon4$\\
$AB|D\colon1$ & $C|D\colon1$,\quad $ABC|D\colon5$,\quad $ABCE|D\colon4$\\
$\varnothing|E\colon1$ & $AB|E\colon3$,\quad $ABCD|E\colon7$\\
\end{tabular}
\end{center}
Each row sums to $11$. The weighted network has $1+5+20+5=31$ users, $a=275$ and $K=561$. With $m=275$ the unweighted network has
\[
 31m+\sum_i(m-w_i)(2m-1)=31\cdot275+5709\cdot549=3{,}142{,}766
\]
users, $J=275\cdot5709=1{,}569{,}975$ and $\alpha(H)=J+K=1{,}570{,}536$. The guaranteed gain of $0.005$ is an absolute gap in a total of this size. Its point
is to show that reversal and nonlinear coding matter at all.

\section{The entropy region as a face}\label{entropy}
We prove Theorem~\ref{face} by applying Section~\ref{network} to the zero form and then fixing the rates of the $P$ users.
Let $n=r$ and $N=\{1,\dots,n\}$.

\topic{The weighted graph}
Use all pairs $(S,i)$ with $i\notin S$, with $c=n!$ and $m_{(S,i)}=|S|!\,(n-|S|-1)!$. Here $m_{(S,i)}$ is the number of orderings of $N$ in which the elements of $S$ come first and $i$ comes next. Summing $f(N)=\sum f(i\mid S)$ over all orderings gives
\[
 n!\,f(N)-\sum_{(S,i)}m_{(S,i)}f(i\mid S)=0 ,
\]
and $\sum_Sm_{(S,i)}=n!$ for each $i$. So \eqref{form} holds with $\Phi=0$. Let $G_0$ be the
network of Section~\ref{network} with these data and weights $w$. For $i=1,\dots,n-1$ add an attachment on the pair $P_i,P_{i+1}$. Call the result $G_1$. Give each new user weight one
and raise the weight of each $P_i$ by one. Write $w_1$ for these weights.

\begin{lemma}\label{calibrated}
The maximum of $w_1\cdot d$ over $\D(G_1)$ is $K+2(n-1)+1/n$. The maximisers are exactly the following points, one for each $h\in\mathcal B_n$:
\begin{equation}\label{facepoint}
 x=\tfrac1nh(N),\qquad p_i=q_i=\tfrac1n,\qquad v_{(S,i)}=\tfrac1n\bigl(1-h(i\mid T_{(S,i)})\bigr),
\end{equation}
with every $W$ user at rate $1-\frac1n$ and every $T$ user at rate $\frac1n$. These points lie in $\D_p(G_1)$ for every prime $p$.
\end{lemma}
\begin{proof}
Let $d\in\D(G_1)$. By Lemma~\ref{restrict} its restriction to $G_0$ is in $\D(G_0)$, and Proposition~\ref{forward} with $\Phi=0$ gives $w\cdot d\le K$. By Lemma~\ref{attach}(a) the
remaining part of the objective is at most
\[
 \sum_{i=1}^np_i+\sum_{i=1}^{n-1}\bigl(2-\max(p_i,p_{i+1})\bigr)\le2(n-1)+\min_ip_i\le2(n-1)+\tfrac1n .
\]
For the first step, let $p_k$ be smallest. Each of the other $p_i$ is at most the maximum over the pair joining $i$ to its neighbour on the side of $k$, and these pairs are distinct. The second holds since $\sum_ip_i\le1$.

Suppose both parts are attained. Then $\min_ip_i=\frac1n$ and $\sum_ip_i\le1$ give $p_i=\frac1n$ for all $i$, and Lemma~\ref{attach}(a) fixes the attachments. In \eqref{fwdsum} the coefficients of $\lambda$ and $\delta$ total
$(n-1)^2c-a<0$ and $(n-1)c-a<0$. So $\lambda=\delta=0$. Then $\sum_j\eta_j=\delta+(n-1)\lambda=0$, so each $\eta_j=0$, which reads $q_j=p_j=\frac1n$. Every inequality that was summed in \eqref{fwdsum} has a positive weight, so each is an equality.
Hence $x=g(N)$ and $v_e=\frac1n-g(i\mid T_e)$ for some $g\in\Ent_n$ with $g(i)\le p_i=\frac1n$. Put $h=ng\in\mathcal B_n$. This is \eqref{facepoint}.

Conversely let $h\in\mathcal B_n$. Proposition~\ref{code} with $g=h/n$ and $b_i=\frac1n$ puts the $G_0$ part of \eqref{facepoint} in $\D_p(G_0)$, with $w\cdot d=K$. Lemma~\ref{attach}(b) adds the attachments at
the stated rates, whose total is $(n-1)(2-\frac1n)$. Adding $\sum_ip_i=1$ gives $2(n-1)+\frac1n$. Lemma~\ref{lift} gives the Gaussian statement.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{face}]
Take $H_r=H(G_1,w_1,m)$ with $m=1+\max w_1$, and let $J$ be its constant. By Proposition~\ref{remove} and Lemma~\ref{calibrated} its largest sum is
$J+K+2(n-1)+\frac1n$.

Consider a point of $\D(H_r)$ with this sum, with rates $y_{i\kappa}$ on the copies. Equality holds in \eqref{average}. As $m-w_i>0$ for every user $i$ of $G_1$, the maximum of $y_{i\kappa}$ over $\kappa$ equals
the average, so all copies carry the same vector $d$. This $d$ is a maximiser in Lemma~\ref{calibrated}. All attachments are at equality with equal old rates, and Lemma~\ref{attach}(a) gives rate $1-d_i$ to their $W$ users and $d_i$ to their $T$ users. So the point is an affine function of $h\in\mathcal B_r$. Conversely every $h\in\mathcal B_r$ gives a point in $\D_p(G_1)$ for every $p$, hence by Lemma~\ref{attach}(b) and
Lemma~\ref{lift} a point of $\D(H_r)$ with the largest sum.

The map from $h$ to the point is affine with rational coefficients. It is injective, with affine inverse, because $1-nv_{(S,i)}=h(i\mid T_{(S,i)})$ gives all increments of $h$.
\end{proof}

If $\D(H_r)$ were a polytope, then its face $\mathcal B_r$ would be one too, and the cone generated by $\mathcal B_r$, which is $\Ent_r$, would be polyhedral. Mat\'u\v{s} \cite{Matus} proved that it is not when $r\ge4$.

\section{When is avoiding interference optimal?}\label{avoidance}
This section proves Corollary~\ref{avoid}. The external input is Theorem 2 of an unreviewed preprint by Chen \cite{Chen}. Take as input integers $c_S$, one for each
nonempty subset $S$ of a finite index set. The theorem says that the inputs for which $\sum_Sc_SH(X_S)\ge0$ holds for every tuple of finite random variables form a co-r.e.-complete
set, and that this is still so when the number of variables is a suitable constant.

We use only that validity is undecidable. Chen reports a Lean proof of the central entropy reduction, which we have not rerun. Konstantinidis, Li and Mogavero \cite[Theorem 1.2]{KLM} state the same completeness theorem independently, also in a preprint, and other proofs are listed in \cite{OKeefe}.

Chen also proves the index coding counterpart of Corollary~\ref{avoid}. By \cite[Theorem 9]{Chen} it is r.e.-complete to decide whether a supplied
scalar linear index code can be strictly improved, even when it is optimal among vector linear codes over every finite field. That proof also builds a graph from a balanced
entropy form. What is new here is that the encoders are separate and the baseline is interference-free scheduling.

Chen's forms need not be balanced. Balancing is a theorem of Chan \cite{Chan}. We include a proof of the part we need. For a set function $h$ on $N$ let
\[
 h^\circ(S)=h(S)-\sum_{i\in S}h(i\mid N\nn i).
\]
Applying \eqref{dual} twice gives $h^{\perp\perp}=h^\circ$.

\begin{lemma}\label{tight}
If $h\in\Ent_n$ then $h^\circ\in\Ent_n$.
\end{lemma}
\begin{proof}
By continuity we may take $h$ to be the entropy vector of a tuple $W$. Put $\beta_i=H(W_i\mid W_{N\nn i})$ and fix $\delta>0$. Take $l$ independent copies. For each $i$ we choose a function $J_i$ of $W_i^l$. If $\beta_i\le\delta$ it is constant. Otherwise it
has $M_i=\lfloor2^{l(\beta_i-\delta)}\rfloor$ values and is chosen at random, independently and uniformly on each word. We claim that, with $\beta_i'=\max(\beta_i-\delta,0)$,
\begin{equation}\label{bins}
 H(J_i\mid W_{N\nn i}^l)\ge l\beta_i'-o(l)
\end{equation}
for all $i$ and some choice of the functions. Given a value $y$ of $W_{N\nn i}^l$, call a word of $W_i^l$ good if its conditional probability is at most $2^{-l(\beta_i-\delta/2)}$. By the law of large numbers the other words have total probability $o(1)$ on average over $y$. Let $\gamma$ be the total
probability of the good words. The good probability in one bin has mean $\gamma/M_i$ and variance at most $2^{-l(\beta_i-\delta/2)}/M_i$. By Cauchy--Schwarz the sum over the bins of the expected absolute deviations is at most $(M_i2^{-l(\beta_i-\delta/2)})^{1/2}\le2^{-l\delta/4}$. So on average $J_i$ is within $o(1)$ of uniform in
total variation, given $y$. A law on $M$ points at total variation distance $\theta$ from uniform has entropy at least $(1-\theta)\log M-1$, by the Fannes--Audenaert inequality. This proves \eqref{bins} on average, and one choice serves all $i$.

The variables $J_i$ with $i\in S$ are functions of $W_S^l$. For $i\notin S$ condition on $W_{N\nn i}^l$ to bound each term of the chain rule from below. This gives
$H(J_N\mid W_S^l)=l\sum_{i\notin S}\beta_i'+o(l)$ for every $S$. Hence
\[
 H(W_S^l\mid J_N)=H(W_S^l)+H(J_N\mid W_S^l)-H(J_N)=l\Bigl[h(S)-\sum_{i\in S}\beta'_i\Bigr]+o(l).
\]
The left side, divided by $l$, is a multiple of an average of entropy vectors, so it lies in $\Ent_n$. Let $l\to\infty$ and then $\delta\to0$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{avoid}]
Let $\Lambda$ be an integer form on $k\ge1$ variables. Let $n=2k$, and let $\Lambda'$ be the form on $2k$ variables $1,\dots,k,1',\dots,k'$ that reads only the first $k$. Put $\Phi=\Lambda'^{\perp}$, so $\Phi(h)=\Lambda'(h\du)$. If $h$ is modular then $h\du=0$, so $\Phi$ is balanced. Its
coefficients are integers, and $\Phi\du(h)=\Lambda'(h^{\perp\perp})=\Lambda'(h^\circ)$.

If $\Lambda\ge0$ is valid, then $\Lambda'(h^\circ)\ge0$ for all $h\in\Ent_n$ by Lemma~\ref{tight}, so $L(\Phi\du)=0$. If it is not valid, take a tuple $W$ with $\Lambda<0$ and let $h$ be the entropy vector of the tuple in which each variable appears twice, $W_{i'}=W_i$. Every variable is then determined by the others, so $h^\circ=h$ and
$\Phi\du(h)=\Lambda(W)<0$. After scaling, $L(\Phi\du)>0$.

Apply Theorem~\ref{transfer} to $\Phi$ and Proposition~\ref{remove} with $m=\max_iw_i$. By Proposition~\ref{code} a single vector attains
$K+L(\Phi\du)$ and lies in $\D_p(G)$ for every prime $p$, so Proposition~\ref{remove}(b) applies to it. The result is an acyclic graph $H$, computed from $\Lambda$, with
\[
 \Sigma(H)=J+K+L(\Phi\du)=\alpha(H)+L(\Phi\du).
\]
So $\Sigma(H)>\alpha(H)$ exactly when $\Lambda\ge0$ is not valid. An algorithm for the former would decide validity.
\end{proof}

An earlier undecidability theorem for sums does not assume Chen's theorem and uses a different baseline. In \cite[Theorem 2]{Half}, itself an unreviewed preprint, the sum is promised to be at most $\theta|\mathcal U|$ for a fixed rational $\theta\in(0,\frac12)$, and equality is the question. That argument does not compare with interference-free sets.

\section{Scope and open questions}\label{scope}
\topic{What is not proved}
All statements concern unit gains known to everyone and exact high-power limits. We do not treat gains unknown to
the transmitters, finite power, or equal rates for all users. We do not know the exact value of $L(\Phi\du)$ in Section~\ref{example}. Theorem~\ref{transfer} gives only an upper bound for the reversed network when $\Phi$ is not valid.

The upper bounds do extend. Lemma~\ref{common} holds word for word when the common observation is an index code and $i\to j$ means that receiver $j$ does not
know message $i$. We make no claim of novelty for that setting.

\topic{Questions}
\begin{itemize}\setlength{\itemsep}{1pt}
\item Is there a small unweighted wireless example? In particular, does Yan's nine-vertex graph have different degrees of freedom in its two directions?
\item Does the forward code of Theorem~\ref{main} survive when transmitters know only which links exist? That would answer Jafar's questions in the original model.
\item How large can the ratio $\Sigma(H)/\Sigma(H^{\mathrm{rev}})$ be?
\item Can $\Sigma(G)$ be computed to any given accuracy?
\end{itemize}

\topic{Checks}
The accompanying scripts verify the explicit example. They check the decomposition, the 31-user graph and its free set, the count of $3{,}142{,}766$ users, the identity \eqref{gap}, and the combination of Shannon terms in Lemma~\ref{mmrv}. They also compute the rates of the forward code
from the received signals in three small networks, and test Lemma~\ref{free}, Proposition~\ref{remove}(c) and the identities of Section~\ref{entropy} in small cases. An optional script solves linear programs over polymatroids, a relaxation that tests the upper bounds, in both directions for three networks with two or three variables. None of this
verifies the limiting arguments.

\end{document}